\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=23mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb}

\usepackage{xcolor}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}

\definecolor{headingink}{HTML}{193447}
\definecolor{linkink}{HTML}{1C597A}
\definecolor{ruleink}{HTML}{8DA7B7}
\hypersetup{%
  colorlinks=true,urlcolor=linkink,linkcolor=linkink,
  pdftitle={Finite two-dimensional classifying spaces for right-angled Coxeter subgroups with acyclic nerves},pdflang={en},
  pdfdisplaydoctitle=true,bookmarksopen=true
}
\makeatletter
\newcommand{\Section}{%
  \@startsection{section}{1}{\z@}{-1.35em plus -.3em minus -.1em}{.45em}%
    {\large\bfseries\color{headingink}}}
\newcommand{\Subsection}{%
  \@startsection{subsection}{2}{\z@}{-1.05em plus -.2em minus -.1em}{.35em}%
    {\normalsize\bfseries\color{headingink}}}
\makeatother

\newcommand{\PaperTitle}[2]{%
  {\raggedright\color{headingink}\bfseries
   \hyphenpenalty=10000\fontsize{25}{30}\selectfont
   \leavevmode\pdfbookmark[0]{#1}{paper-title}#2\par}%
  \nobreak\vspace{.6em}%
  {\color{ruleink}\hrule height .7pt}%
}

\begin{document}
\fontsize{10.95}{14.5}\selectfont
\PaperTitle{Finite two-dimensional classifying spaces for right-angled Coxeter subgroups with acyclic nerves}{Finite two-dimensional classifying spaces for right-angled Coxeter subgroups with acyclic nerves}
\medskip{\large Siyuan Li\par}

\Section*{\pdfbookmark[1]{Abstract}{heading-1}Abstract}

We construct finite two-dimensional classifying spaces for every torsion-free finite-index subgroup of certain right-angled Coxeter groups. The nerve may be acyclic and have nontrivial fundamental group. This disproves the conjecture attributed to Bestvina in Davis’s \emph{Nonpositive curvature and reflection groups}, Conjecture 11.13. Our examples include the barycentric subdivision of the six-pentagon spine of the Poincaré homology sphere.

The construction applies to a finite acyclic flag triangulation obtained from a connected graph by attaching at most eight disks. For more disks we give a criterion in terms of the orbits of special subgroups on cosets. The proof changes two-cell attaching maps on the quotient of the union of the chamber mirrors. The new relations kill the fundamental groups of the chamber boundaries while leaving the cellular boundary maps of a specified cover unchanged.

\Section*{\pdfbookmark[1]{1. The question and the result}{heading-2}1. The question and the result}

Write $\operatorname{gd}G$ for the least dimension of a CW complex $K(G,1)$, with no finiteness restriction on its cells. Write $\operatorname{cd}_{\mathbb Z}G$ for the projective dimension of the trivial integral group module. All acyclicity statements below refer to reduced integral homology.

Let $L$ be a finite two-dimensional flag simplicial complex with vertex set $S$. Define
\[
 W=W_L=\langle S\mid s^2=1\ (s\in S),\ st=ts\ (\{s,t\}\in L)\rangle .
\]
In \href{https://people.math.osu.edu/davis.12/np1.pdf#page=30}{Davis, \emph{Nonpositive curvature and reflection groups}, §11(f), p. 30}, $L$ is assumed to be two-dimensional, flag, acyclic and not simply connected, and $\Gamma$ ranges over torsion-free finite-index subgroups of $W$. Conjecture 11.13, attributed there to Bestvina, reads “For any $\Gamma$ as above, $\operatorname{gd}(\Gamma)=3$.”

A related proposal appears in \href{https://topology.nipissingu.ca/tp/reprints/v31/tp31132.pdf#page=20}{Davis’s contribution to the 2006 Spring Topology and Dynamical Systems Conference problem collection, §4.1, p. 397}. The short formulation there leaves the flag hypothesis implicit. We work throughout with finite flag nerves. \href{https://people.math.osu.edu/davis.12/davisbook.pdf#page=171}{Davis, \emph{The Geometry and Topology of Coxeter Groups}, first edition, §8.5, pp. 154–156} discusses the expected dimension and singles out the six-pentagon example in Remark 8.5.7(i). We give explicit attaching data for that example in §6.

By a \textbf{disk decomposition} of $L$ we mean a connected graph subcomplex $J$ and finitely many triangulated closed disks $D_1,\ldots,D_n$, $n\ge1$, attached to $J$ by boundary edge paths. The only identifications are on the disk boundaries, and the triangulations agree with $L$ in the sense that every triangle maps isomorphically onto a simplex. A boundary path can use the same graph edge several times. If $L$ is acyclic, the connecting homomorphism of $(L,J)$ gives
\[
 \mathbb Z^n=H_2(L,J;\mathbb Z)\xrightarrow{\ \cong\ }H_1(J;\mathbb Z).
 \tag{1}
\]
In particular, $J$ has first Betti number $n$. Let $S_i\subset S$ consist of all vertices occurring in triangles of $D_i$, including boundary vertices. For $U\subset S$, write $W_U$ for the subgroup generated by $U$.

\textbf{Theorem 1.} Suppose that $L$ is acyclic and has a disk decomposition as above. Let $G\le W$ have finite index and meet every conjugate of every simplex subgroup $W_T$, $T\in L$, trivially. Put $\mathcal C=G\backslash W$. For each $i$ consider the orbits of the right action of $W_{S_i}$ on $\mathcal C$. Suppose that, from every such orbit for every $i$, one can choose a representative in $\mathcal C$ so that all the chosen representatives are distinct, even for different $i$. Then $G$ has a finite classifying space of dimension at most two.

\textbf{Corollary 2.} The conclusion holds in each of the following cases.

\begin{enumerate}
\item There are at most eight disks and $G$ is any torsion-free finite-index subgroup of $W$.
\item The inequality $\sum_i 2^{-|S_i|}\le1$ holds and $G$ is any finite-index subgroup of $W$ contained in $[W,W]$.
\end{enumerate}

If $L$ is not simply connected, the groups in the theorem satisfy
\[
 \operatorname{cd}_{\mathbb Z}G=\operatorname{gd}G=2 .
\]

To see the choice of representatives, denote by $C_i(b)$ the orbit of $b\in\mathcal C$ for index $i$. It suffices that
\[
 \sum_i |C_i(b)|^{-1}\le1\qquad(b\in\mathcal C).       \tag{2}
\]
Indeed, assign to each orbit, labeled with its index, unit mass spread uniformly over its members. In any subfamily the mass at each member of the union is at most one. The union thus has at least as many members as there are labeled orbits in the subfamily. Hall’s marriage theorem gives the desired choice.

For a simplex $T$, the generators commute and have independent images in $W_{\mathrm{ab}}=(C_2)^S$, so $W_T\cong(C_2)^T$. Each $S_i$ contains the vertices of a triangle. The corresponding group of order eight acts freely on $\mathcal C$ by the intersection assumption, which holds in particular for torsion-free $G$. Hence $|C_i(b)|\ge8$. For $G\le[W,W]$ the intersection assumption follows from the same abelianization, and each orbit projects onto a translate of the coordinate subspace on $S_i$ in $(C_2)^S$. This proves the two sufficient conditions. For $G=[W,W]$ the second inequality is also necessary for the stated choice of representatives, by counting all labeled orbits. We prove the dimension assertion in §5.

The key point of the proof is that each small triangular face is shared by two chambers. We can prescribe its new attaching word once. We use a tree in each orbit to arrange that at every chamber except its root, this prescription imposes a chosen basis word in the graph $J$. Since all roots are distinct, each copy of the graph then has cyclic image. This makes all the changes to the original attaching words trivial in the new fundamental group.

\Section*{\pdfbookmark[1]{2. The chamber boundaries}{heading-3}2. The chamber boundaries}

We record the required properties of the Davis complex. Include the empty simplex, with $W_\varnothing=1$. Let $\Sigma$ be the order complex of the left cosets $wW_T$ of simplex subgroups, ordered by inclusion. Let $M$ be the full subcomplex on the nonempty types $T$. The chamber $K_w$ of cosets containing $w$ is a cone with apex $\{w\}$ and base $A_w\cong\operatorname{sd}L$, the barycentric subdivision of $L$. We have $M=\bigcup_w A_w$. The type map on $M$ restricts to an isomorphism on every $A_w$. A simplex of $K_w$ with type chain $T_0\subsetneq\cdots\subsetneq T_a$ belongs precisely to those chambers with labels in $wW_{T_0}$.

\textbf{Lemma 3.} The complex $\Sigma$ is contractible, and $M$ is connected and acyclic.

\textbf{Proof.} Order the chambers by nondecreasing word length, ordering ties arbitrarily. For $w\in W$ put $I(w)=\{s:\ell(ws)<\ell(w)\}$. We recall why this is a simplex and why $w$ is the unique element of least length in $wW_T$ if $I(w)\cap T=\varnothing$.

Work with words up to swaps of adjacent distinct commuting letters. Delete two occurrences of the same letter if every intervening letter is distinct from it and commutes with it. Eligibility of the pair is invariant under the allowed swaps, since the relative order of noncommuting occurrences and of equal occurrences is fixed. Two deletions with disjoint sets of endpoints can be made in either order. For a shared endpoint the relevant word is $sUsVs$, and the two outcomes $UVs$ and $sUV$ differ only by swaps. Length decreases, so induction gives a unique terminal class under swaps. It is unchanged by insertion or deletion of $ss$ and hence is a normal form for the presentation of $W$. The letters movable to the last position of a reduced word are exactly $I(w)$. They commute pairwise, and flagness makes them a simplex. If $T$ misses $I(w)$, appending distinct letters of $T$ to a reduced word for $w$ causes no deletion. Any previous last occurrence of such a letter was already blocked by a noncommuting letter. This proves both assertions.

For $w\ne1$, the intersection of $K_w$ with earlier chambers is the union of the panels in $A_w$ indexed by $s\in I(w)$, a panel consisting of the chains whose least type contains $s$. Indeed, such a chain is shared with $K_{ws}$, and if its least type misses $I(w)$ no earlier chamber contains it. The same intersection occurs when we adjoin the bases $A_w$ alone. Every nonempty subfamily of the indicated panels has nonempty contractible intersection, since the corresponding set of letters is a least type for the intersection. Their union is contractible, by the nerve lemma or induction using gluing along subcomplexes.

The chambers are contractible, and the bases are connected and acyclic. Gluing along these intersections gives a contractible union at every finite initial stage for the chambers and a connected acyclic union for the bases, by homotopy gluing and the Mayer–Vietoris sequence, respectively. Finite chains and maps from spheres have image in finite stages, since these complexes are locally finite. The assertion follows by Whitehead’s theorem. $\square$

The intersection condition makes the $G$-action free. In fact, each vertex stabilizer in $W$ is a conjugate of a simplex subgroup, and the vertices of a simplex have distinct types. The action is properly discontinuous by local finiteness and finiteness of stabilizers in $W$. Write
\[
 B=M/G,\qquad X=\Sigma/G,\qquad A_b\subset B\quad(b=Gw)
\]
for the quotient of the union of the bases, the whole quotient, and the image of $A_w$. Both quotients are finite. The type map still identifies each $A_b$ with $\operatorname{sd}L$, so each copy is embedded. The space $X$ is a $K(G,1)$ obtained from $B$ by coning off all $A_b$.

A triangular face of $B$ has type chain $\{s\}\subset e\subset\sigma$ for an edge $e$ and a triangle $\sigma$ of $L$. It belongs to precisely two bases $A_b$ and $A_{bs}$, which are distinct. In both it lies in the disk with the same index $i$, determined by $\sigma$. Conversely, for each $s\in S_i$ and $b\in\mathcal C$ there is such a face in disk $i$ shared with $A_{bs}$. We call these faces the small triangles, to distinguish them from the original triangles of $L$.

\Section*{\pdfbookmark[1]{3. Disk boundary words}{heading-4}3. Disk boundary words}

Choose a basepoint and a maximal tree in $J$. In $\pi_1J$, a free group of rank $n$, denote the oriented and based disk boundary words by $r_i$. By (1) their exponent-sum rows in a free basis form a unimodular matrix. There is a free basis $c_1,\ldots,c_n$ with the same respective exponent-sum rows. Indeed, elementary integral row operations give every unimodular matrix, and row exchanges, negations and additions lift to permutations, inversions and Nielsen multiplications of a free basis. Fix edge paths representing all these words. Put
\[
 h_i=r_i c_i^{-1}\in[\pi_1J,\pi_1J].                         \tag{3}
\]
Use subscripts $b,i$ for the corresponding paths in the copy $J_b$ of the subdivided graph in $A_b$.

Choose one orientation and initial vertex for each small triangle $t$ of $B$, and write $u_t$ for its boundary path. All paths are multiplied in traversal order. We use the free edge-path groupoid of the one-skeleton, so the only reductions at this stage are backtracking cancellations.

\textbf{Lemma 4.} For each $b,i$ there is an identity in this groupoid
\[
 r_{b,i}=\prod_{\nu=1}^{a} p_\nu u_{t_\nu}^{\epsilon_\nu}p_\nu^{-1},
 \qquad \epsilon_\nu\in\{1,-1\},                              \tag{4}
\]
in which every small triangle of disk $i$ in $A_b$ appears once. The paths $p_\nu$ start at the basepoint of $J_b$ and end at the initial vertices of the indicated triangles.

\textbf{Proof.} Work first in the abstract subdivided disk. Take a spanning tree of its dual graph including an exterior vertex, rooted at that vertex. This graph is connected, since paths between interior points can avoid vertices and cross edges one at a time. For every tree edge fix the actual common side of the two regions. Visit the triangles in parent-before-child order. In the current perimeter word replace the side leading to the parent by the route along the other two sides of the triangle. Keep the unreduced word throughout. The specified side occurs exactly once at this step. For a child of the exterior vertex it was present initially, and otherwise only its parent could have introduced it.

The old perimeter equals a conjugate of the boundary of this triangle, with the appropriate sign, times the new perimeter. The conjugating path includes the initial segment up to the replaced side and the change of starting vertex. After the last step the word uses only the remaining edges. They form a tree, since the same ordering gives elementary collapses of the disk, each triangle being removed with its side toward the already removed parent. Thus the last word reduces freely to the empty path. Multiply the identities and change basepoint. Passing to the prescribed boundary identifications preserves the free word identity even when different boundary edges have the same image. $\square$

\Section*{\pdfbookmark[1]{4. Changing the attaching maps}{heading-5}4. Changing the attaching maps}

For each $i$ form the graph on $\mathcal C$ with edges $b$ to $bs$ for $s\in S_i$. Its components are exactly the orbits in Theorem 1. In each component choose a spanning tree rooted at the representative supplied by that theorem. Orient each tree edge toward the root. For each edge choose one witnessing $s$ and one shared small triangle of type $\{s\}\subset e\subset\sigma$ in disk $i$. These choices pick distinct small triangles, since a triangle determines its two chambers and its disk index. For any fixed chamber and disk, the chosen faces in it are precisely the ones for incident tree edges in that component.

We keep the one-skeleton of $B$ and use a new attaching word $u_t k_t^{-1}$ for each small triangle. Here $k_t$ is a loop at the initial vertex of $u_t$. Set $k_t=1$ on unchosen triangles. In each tree work from the leaves toward the root, processing each nonroot chamber once. When processing chamber $b$ in the tree for disk $i$, replace every $u_{t_\nu}$ on the right of (4) by $k_{t_\nu}$. Only one of these loops is still unspecified, that of the edge to the parent. Write the resulting expression as
\[
 U p k_t^\epsilon p^{-1} V .
\]
The factors $U,V$ are already determined. Define
\[
 k_t^\epsilon=p^{-1}U^{-1}h_{b,i}V^{-1}p.                    \tag{5}
\]
All words on the right are paths in the old one-skeleton. This is a finite recursion, and every $k_t$ is a product of conjugates of the $h_{b,i}$ and their inverses. No equation is imposed at the root in this recursion. There is exactly one attaching word per original small triangle. Denote the resulting finite two-complex by $Y$.

\textbf{Lemma 5.} The maps from the common graph $B^{(1)}=Y^{(1)}$ to $Y$ and $X$ induce the same kernel on fundamental groups, and $\pi_1Y\cong G$.

\textbf{Proof.} In $Y$ the relation $u_t=k_t$ holds for each small triangle. For every nonroot pair $(b,i)$, equations (4) and (5) imply
\[
 r_{b,i}=h_{b,i}=r_{b,i}c_{b,i}^{-1}.
\]
Hence $c_{b,i}=1$. At each chamber $b$, at most one disk index was a root there. Thus the image of $\pi_1J_b$ is generated by at most one element. It is cyclic, so (3) makes every $h_{b,i}$ trivial, including the one at a possible root. By the product description after (5) all $k_t$ are now trivial. This argument has used no root equation.

Consequently all old small-triangle relations hold in $Y$. They give $r_{b,i}=1$ for all pairs, so (3) kills the remaining basis element in each chamber as well. The map $\pi_1J_b\to\pi_1A_b$ is surjective, since $A_b$ is obtained by attaching disks. Thus every loop in the one-skeleton of every $A_b$ is trivial in $Y$. These and the original triangle relations suffice to present $\pi_1X$ on the common graph, by van Kampen applied to the cones. Conversely, in $X$ every $u_t$ and every $h_{b,i}$ is already trivial, so all the new attaching words are trivial. Both maps from the graph are surjective on fundamental groups, which proves the assertion. $\square$

\textbf{Lemma 6.} The universal cover of $Y$ is contractible.

\textbf{Proof.} The cover $M\to B$ is obtained by restricting $\Sigma\to X$. By Lemma 5 its restriction to the common graph agrees with the one-skeleton of the universal cover of $Y$, after choosing basepoints. Every loop in a chamber graph $J_b$ lifts to a closed loop at every lift of its basepoint. Sending such a loop to the integral edge chain of its lift is a homomorphism to an abelian group. By (3) every lift of every $h_{b,i}$ therefore has zero edge chain. A conjugating path and its reverse cancel in the edge chain since the intervening loop lifts closed. The same zero-chain assertion follows for every $k_t$.

Thus the lift of $u_t k_t^{-1}$ has exactly the edge chain of the corresponding lift of $u_t$. Matching the two-cells by their labels and starts of lifts gives an isomorphism of augmented cellular chain complexes over $\mathbb ZG$
\[
 C_*(\widetilde Y)\cong C_*(M).
\]
By Lemma 3 the right side is acyclic. The left side comes from a simply connected CW complex, hence $\widetilde Y$ is contractible by the Hurewicz and Whitehead theorems. $\square$

This proves Theorem 1.

A simpler choice suffices whenever there is a function $j:\mathcal C\to\{1,\ldots,n\}$ such that, for $i\ne j(b)$, some $s\in S_i$ satisfies $j(bs)=i$. In the graph for disk $i$, keep an edge from every $b$ with $j(b)\ne i$ to one such $bs$, and use all chambers labeled $i$ as roots. These are forests of stars, and the proof above applies without change. For two disks and $G$ contained in the even-length subgroup, alternating the two labels by word-length parity gives exactly this construction.

\Section*{\pdfbookmark[1]{5. The lower bound}{heading-6}5. The lower bound}

Assume that $\pi_1L\ne1$. The graph of $L$ contains an induced cycle of length at least four. Here is a short proof. If a finite graph has no such cycle, its connected components have contractible flag complexes, by induction on the number of vertices. In a connected noncomplete graph take two nonadjacent vertices and an inclusion-minimal set separating them. Every vertex of the separating set has a neighbor in each of the two components containing the designated vertices, by minimality. If two vertices of the separating set were nonadjacent, shortest paths joining them through those two components would form an induced cycle of length at least four. The separating set is therefore a clique. The induced graphs on this clique together with each complementary component are smaller and connected. Their flag complexes are contractible by induction and are glued along the simplex on the separating set, proving the claim. The complete-graph case starts the induction.

Let $I$ be the vertices of an induced cycle of length $m\ge4$. The special subgroup $W_I$ has exactly the presentation given by that cycle, since killing the other generators gives a retraction. The associated Davis complex in cubical form has a vertex for every element of $W_I$ and a cube for each coset of a simplex subgroup, with faces the subcosets. These cubes are glued along faces. In fact, two intersecting cosets can be written with the same representative, and the intersection of the corresponding simplex subgroups is the subgroup on the common vertices, by retraction. The barycentric subdivision is precisely the order complex used in Lemma 3, whose contractibility proof required only flagness for this assertion.

Put $G_0=G\cap[W_I,W_I]$. This is a finite-index subgroup of $W_I$ acting freely, and each cube in the quotient has its vertices distinct because abelianization separates them within a cube. The quotient is a finite two-dimensional $K(G_0,1)$. Each edge belongs to exactly two squares, one for each neighbor of its type in the induced cycle. The sum of all squares modulo two is a nonzero cycle and there are no three-cells. Hence $H_2(G_0;\mathbf F_2)\ne0$. Restricting a projective resolution over $\mathbb ZG$ to $\mathbb ZG_0$ preserves projectivity, so $\operatorname{cd}_{\mathbb Z}G\ge2$. Theorem 1 supplies the reverse bound and the claimed geometric dimension.

\Section*{\pdfbookmark[1]{6. The six-pentagon example}{heading-7}6. The six-pentagon example}

Here is a small explicit nerve for which all the groups in Corollary 2(1) have geometric dimension two. We describe the quotient polygons so that the claim about dimension can be checked without any three-manifold recognition theorem.

The nerve here is the 21-vertex example in \href{https://arxiv.org/pdf/1504.02704v4#page=12}{Leary and Petrosyan, §5, Example 1}. Indeed $P_0$ is obtained from $P$ by the even permutation $(2\,3\,4)$, and translations of the labels are even. Thus the six distinct unoriented cycles in (6) account for the twelve 5-cycles in one conjugacy class of $A_5$, paired by inversion. We use this known nerve to construct finite two-dimensional models for the subgroups in Corollary 2(1).

On the complete graph with vertex set $\mathbb Z/5$, attach six pentagons along the following simple cycles, with indices read modulo five,
\[
 P=(0,1,2,3,4),\qquad
 P_i=(i,i+1,i+3,i+4,i+2)\quad (i\in\mathbb Z/5).
 \tag{6}
\]
Let $L$ be the order complex of the nonempty cells of this regular cell complex. It is a flag triangulation, since pairwise comparable cells form a chain. It has $5+10+6=21$ vertices. The subdivided graph and pentagons form a disk decomposition with $n=6$.

Take a spanning tree consisting of the first four sides of $P$. Its remaining side is eliminated by the relation for $P$. Denote the remaining five generators, directed from $i$ to $i+2$, by $x_i$. The boundary of $P_i$ now reads $x_{i+1}x_{i+2}^{-1}x_i^{-1}$. Thus the fundamental group has the cyclic presentation
\[
 x_{i+1}=x_i x_{i+2}\qquad(i\in\mathbb Z/5).
\]
In the abelianization, starting with $a,b$ gives the successive entries $b-a,-a,-b,a-b,a$. Period five forces $a=b=0$. The Euler characteristic is $5-10+6=1$, so $H_2$ has rank zero and is zero since it is a subgroup of a free abelian group. This proves acyclicity. For nontriviality, in the next display each row lists the images of $0,1,2,3,4$ in order, and permutations act by composition with the right factor first.
\[
\begin{array}{c|ccccc}
x_0&1&2&3&4&0\\
x_1&2&0&4&1&3\\
x_2&1&4&3&0&2\\
x_3&3&2&4&1&0\\
x_4&2&4&1&0&3
\end{array}
\]
The rows satisfy $x_i^{-1}x_{i+1}=x_{i+2}$, including the two wrap-around cases. They give a nontrivial permutation representation. Corollary 2 therefore gives finite two-dimensional models and $\operatorname{gd}G=2$ for every torsion-free finite-index subgroup.

For example, color the vertices of $L$ by the dimensions $0,1,2$ of the original cells. Mapping each Coxeter generator to the corresponding standard basis vector of $(C_2)^3$ gives an index-eight kernel satisfying the intersection condition, since the three colors in every triangle are distinct. The construction in Theorem 1 gives this kernel a finite-dimensional classifying space and hence it is torsion-free. Indeed, an element of prime order would give, by restriction, a finite-length free resolution of the trivial module for a cyclic group of prime order, contrary to the periodic resolution. The commutator subgroup, of index $2^{21}$ in $W$, lies in this kernel.

\Subsection*{\pdfbookmark[2]{Identification with the dodecahedral spine}{heading-8}Identification with the dodecahedral spine}

We include the incidence check relating (6) to the example in Davis’s Remark 8.5.7(i). Use the \href{https://www.math.u-bordeaux.fr/~mbachelo/PDS.html}{standard Poincaré face pairing} with one tenth of a full turn between opposite faces. The following combinatorial prescription fixes the convention independently of angle notation.

Name the vertices of a dodecahedron in successive rings $a_i,b_i,c_i,d_i$ for $i\in\mathbb Z/5$. The top face and the five faces along it are
\[
 (a_0,a_1,a_2,a_3,a_4),\qquad
 (a_i,a_{i+1},b_{i+1},c_i,b_i).
\]
The other faces are their antipodes, where the antipodal involution exchanges $a_i$ with $d_{i+2}$ and $b_i$ with $c_{i+2}$. To pair each of the six listed faces with its opposite, move two positions forward on the top list or two positions backward on a side list, then take the antipode. The signs differ because the common top edge is read in the same direction on the two lists. In consistently oriented faces the shift is uniform. In parallel face planes the antipodal map contributes a half turn and two pentagon steps contribute two fifths of a turn, leaving one tenth of a turn up to sign. Reversing the convention reflects the construction.

The vertex classes have labels
\[
 a_i\mapsto i,\qquad b_i\mapsto i+2,\qquad c_i\mapsto i-1,\qquad d_i\mapsto i+1 .
\]
Indeed the top pairing sends $a_i$ to $d_{i-1}$, and the $i$th side list is paired in order with
$(b_{i+3},c_{i+2},d_{i+2},d_{i+3},c_{i+3})$.
These identifications preserve the displayed labels and connect all four vertices of each label. The edge classes, written as unordered endpoints, are
\[
 \{a_i a_{i+1},\, d_{i-1}d_i,\, b_{i+3}c_{i+2}\},
 \qquad
 \{a_i b_i,\, b_{i+3}c_{i+3},\, c_{i+1}d_{i+1}\}.
\]
The pairings join the three edges in each class, and different classes have different pairs of vertex labels. Thus the quotient graph is the complete graph on five vertices, and the six face boundaries are exactly (6). Removing a small open ball in the interior of the single three-cell leaves a space retracting by a collar onto this two-skeleton. This identifies the six-pentagon spine and its barycentric subdivision. The direct calculation above also proves the counterexample to Conjecture 11.13 independently of this identification.

\Section*{\pdfbookmark[1]{7. Two disks and the scope of the result}{heading-9}7. Two disks and the scope of the result}

A second example starts from the presentation complex
\[
 \langle x,y\mid r_1=x^2y^{-5},\quad r_2=x^2(xy^{-1})^{-3}\rangle .
\]
Use the flag triangulation of \href{https://raw.githubusercontent.com/openai/math/main/preprints/A-finitely-generated-counterexample-to-the-Eilenberg-Ganea-conjecture-September-23-2026/paper.pdf#page=13}{\emph{A finitely generated counterexample to the Eilenberg–Ganea conjecture}, Lemma 4.1, pp. 13–14}. Subdivide each generator circle into at least three edges. In each attaching polygon cone the boundary to a new interior point, keeping radial edges distinct for distinct boundary occurrences. Each closed sector is embedded. The order complex of the nonempty cells of this regular decomposition gives an admissible flag triangulation with two disks. The exponent-sum rows $(2,-5),(-1,3)$ have determinant one, so the complex is acyclic. Sending $x$ to $(1\,2)(3\,4)$ and $y$ to $(1\,2\,3\,4\,5)$ gives a nontrivial representation since $xy^{-1}$ has order three. In (3) one may take
\[
 c_1=(xy^{-2})(xy^{-3}),\qquad c_2=(xy^{-3})^{-1}.
\]
Indeed $a=xy^{-2}$ and $b=xy^{-3}$ are a free basis with inverse substitution $y=b^{-1}a,\ x=ay^2$, and $(ab,b^{-1})$ is again a basis.

\Subsection*{\pdfbookmark[2]{A two-disk spine}{heading-10}A two-disk spine}

There is also a geometric two-disk example. \href{https://doi.org/10.1016/j.topol.2008.10.015}{Cavicchioli, Spaggiari and Telloni, \emph{Topology of compact space forms from Platonic solids. I}, Theorem 2.2 and case $M_7$, pp. 816 and 819} give a spine of the Poincaré homology sphere with presentation
\[
 \langle u,v\mid v^5u^2,\ (vu)^2vu^{-1}\rangle .
\]
The parameters of their theorem are $x=v,\ y=u,\ p=5,\ n=2,\ k=2,\ m=1,\ q=-1$. Both coprimality conditions hold, the multiplicities are $5,2,3$, and the second word is $(v u^{2-1})^2v u^{-1}$. These statements may also be checked in the \href{https://www.academia.edu/109541692/Topology_of_compact_space_forms_from_Platonic_solids_I}{full-text transcription}. For the application to Coxeter groups the two words suffice. Their exponent-sum rows on $(u,v)$ are $(2,5),(1,3)$, with determinant one, and the substitutions $u=(1\,2)(3\,4),\ v=(1\,2\,3\,4\,5)^{-1}$ give a nontrivial permutation image since $vu$ has order three and $u=u^{-1}$.

Subdividing each generator circle into three edges and coning the two polygon boundaries as above gives seven vertices, $6+21+18=45$ edges and $21+18=39$ triangles before barycentric subdivision. The resulting flag nerve has $91$ vertices, and Corollary 2(1) applies. The reduction of a word by canceling inverse letters can change the attaching polygon, so we keep this triangulation distinct from the preceding one.

\Subsection*{\pdfbookmark[2]{Scope}{heading-11}Scope}

The ordinary geometric-dimension assertion in Conjecture 11.13 fails even for the particular spine of §6. The proof constructs models for torsion-free subgroups. It makes no assertion about proper actions of the full Coxeter group on contractible two-complexes. The implication in \href{https://arxiv.org/pdf/2605.07853v1#page=20}{Leary and Petrosyan, Corollary 5.21} goes from a counterexample among Coxeter commutator subgroups to a counterexample among Bestvina–Brady groups. Our construction does not reverse that implication, and the height kernel in the cited preprint on Eilenberg–Ganea is a different group.

The criterion involves the given nerve and disk decomposition. Subdividing further may change the Coxeter group. When the orbit representatives cannot be chosen, the theorem gives no conclusion about that group. In particular, \href{https://arxiv.org/pdf/math/0212142v3#page=45}{Hillman’s question, §2.3, before Theorem 2.8}, asking for finite two-dimensional classifying spaces for all finitely presented groups of integral cohomological dimension two, remains undecided by this argument.

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. AI agents developed the arguments and prepared the text. The Lean development treats the specified index-eight subgroup. The broader result in the article is a written argument. AI also assisted with preparation of this edition. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/bestvina-index-eight/tree/880c4874bbbb6be351c4ea4228d910b9f4127a19}{Public project materials, revision \texttt{880c4874bb}.}\par\endgroup
\end{document}